\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array}
\usepackage[margin=0.93in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{Bounds for the Eliahou number at depth four:\\
sharp profile obstructions and two extremal conjectures}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let \(S\) be a numerical semigroup of multiplicity \(m\), conductor
\(3m<c\le4m\), and Eliahou number \(W_0\). Write \(A\) for the number
of right primitives, \(e\) for the number of left primitives, and
\(\delta=c-3m\). Among the left primitives \(m+a\) with
\(0<a<\delta\), let \(r\) count offsets below \(\delta/2\), and \(h\)
count those at or above it. We obtain the profile bound
\[
 W_0\ge\min\left\{0,\,
 \Phi(r,h)\right\},\quad
 \Phi(r,h)=2\binom{r+2}{3}-r\binom h2-\binom{h+1}{3}.
\]
Every profile admits an example attaining \(\Phi\), so this is the
exact negative range and minimum where \(\Phi<0\).
We prove \(W_0+A\ge0\) when \(r\le1\), \(h\le3\), or
\(\Phi\ge0\), without restricting later left primitives, and bound
any counterexample to \(m<25000h^3\).
We establish \(W_0\ge-\binom e3\), Conjecture~4.2 of
Eliahou--Fromentin arXiv:1710.03623v1, and identify its equality
case for \(e\ge3\). Their Conjecture~4.3 concerns a different objective
\(W_0-\rho\), whose exact minimum at fixed \(e\) over all multiplicities
is \(-\binom e2-\binom{e+1}3\); a comparison with the same multiplicity,
conductor and \(e\) refutes the characterization as printed in v1.
The proofs are of the stated bounds only; the unrestricted
depth-four conjecture of Marashdeh is not settled here.
\end{abstract}

\section*{Introduction and statements}

A numerical semigroup is a cofinite additive submonoid of
\(\mathbb N_0\). Let \(m=\min(S\setminus\{0\})\) and let \(c\) be
the least integer such that \(c+\mathbb N_0\subseteq S\).
The depth is \(q=\lceil c/m\rceil\). The present paper concerns
\(q=4\), hence \(3m<c\le4m\), and sets
\(\delta=c-3m\), \(\rho=4m-c=m-\delta\).
Write \(S^+=S\setminus\{0\}\), let \(P\) denote the primitive elements,
and define
\[
 L=S\cap[0,c),\quad n=|L|,\quad e=|P\cap L|,\qquad
 D=(S^++S^+)\cap[c,c+m),\quad A=m-|D|.
\]
Here \(e\) counts left primitives rather than the embedding dimension,
which is \(e+A\), and \(n\) includes zero. The Eliahou number and the
quantity of interest are
\[
 W_0=en-4|D|+\rho=en+4A-c,\qquad F=W_0+A=en+5A-c.
\]
The ordinary Wilf number is \(W=(e+A)n-c=F+(n-5)A\).
In particular a statement concerning \(W\) alone is not a statement
about \(F\). Marashdeh \cite[Conjecture~6.2]{marashdeh} proposes
\(F\ge0\) for every depth-four semigroup.

The Eliahou number is nonnegative through depth three
\cite[Section~6]{eliahou}, but Eliahou and Fromentin constructed
depth-four examples with negative \(W_0\) \cite{ef}.
Their unshifted and shifted extremal questions in version~1,
Conjectures 4.2 and 4.3, respectively, motivate the last part of this
article. The known examples, the existence of arbitrarily negative
values, and distinct-multiset-sum constructions themselves are prior
work. Marashdeh's Theorem~3.1 already obtains the upper-half
bound for first-level profiles, with no later left generators;
his Theorems 4.8, 4.10 and 5.3 study other first-level profiles.
In particular the case of exactly two high letters is treated there
under a further condition. We keep all later left generators in the
argument and refine the bounds using the two counts defined below.

Write \(R,H\) for the sets of offsets of the primitives \(m+a\)
with \(0<a<\delta\), split at \(\delta/2\):
\[
 R=\{a: m+a\in P,\ 0<a<\delta/2\},\qquad
 H=\{a: m+a\in P,\ \delta/2\le a<\delta\},
 \quad r=|R|,\ h=|H|.
\]
Thus the first-level primitive count is \(r+h+1\), including \(m\).
There is no restriction on left primitives at or above \(m+\delta\).
Define
\[
 \Phi(r,h)=2\binom{r+2}{3}-r\binom h2-\binom{h+1}{3}.
\]

\begin{theorem}[Profile bounds and restricted depth-four cases]
Under the conventions above,
\[
 W_0\ge \min(0,\Phi(r,h)).
\]
For every pair \(r,h\ge0\) there are depth-four examples realizing
\(W_0=\Phi(r,h)\); consequently if \(\Phi<0\), it is the exact
minimum for that profile, and if \(\Phi\ge0\), negative \(W_0\) is
impossible. No positive minimum is asserted for \(\Phi>0\).

Moreover \(F\ge0\) if \(r\le1\), \(h\le3\), or \(\Phi\ge0\).
In the case \(r=0,h\ge1\) the stronger \(F\ge h-1\) holds.
A counterexample to \(F\ge0\) must satisfy
\[
 r\ge2,\quad h\ge4,\quad r+1<\tfrac32h,\quad
 0\le A<-\Phi,\quad m<25000h^3.
\]
\end{theorem}

Sections~1--7 prove the result. In particular, for
\begin{equation}\tag{1}
 h\ge2,\quad r\ge h-1,\quad
 2r(r+1)(r+2)\ge3rh(h-1)+h(h^2-1)
\end{equation}
the profile analysis yields \(W_0\ge0\), as it also does for \(h\le1\).
The weighted analysis proves the remaining stated cases of \(F\ge0\).
A finite multiplicity bound is conditional on fixing \(h\); it is not
a claim of practical exhaustibility. For instance the first remaining
profile \(r=2,h=4\) allows multiplicities up to \(1{,}599{,}999\).

\begin{theorem}[Extremal consequences]
Every depth-four semigroup satisfies \(W_0\ge-\binom e3\).
For \(e\ge3\) the equality condition is given in Section~8.
For fixed \(e\ge1\), with multiplicity allowed to vary, the exact minimum is
\[
 \min (W_0-\rho)=-\binom e2-\binom{e+1}3 .
\]
The equality condition and explicit constructions are given in
Section~8. These conclusions settle the stated unshifted bound and
refute the shifted characterization in Conjectures 4.2 and 4.3,
respectively, of the version~1 preprint \cite[Section~4.1]{ef}.
\end{theorem}

We use marked factorizations, as in Svoray \cite{svoray} and
Uyar \cite{uyar}, but retain only the Ap\'ery columns generated
by left primitives. A two-cost accounting on the right interval
distinguishes the bounds on \(W_0\) from the analysis of \(F\).
The cubic bound adapts Uyar's switching and two-end argument to this
restricted diagram, with right primitive columns accounted for
separately. Earlier ordinary-Wilf sufficient conditions are not used
as surrogates for \(F\ge0\). The finite census in Section~9 repeats
part of Bacher's already reported conductor range \cite{bacher}
and is solely corroborative. The general depth-four case is not resolved here.

\section{A factorization diagram}\label{a-factorization-diagram}

Let \(Y\) consist of the primitive elements \(m+y\) with
\(\delta \le y<m+\delta\), recorded by their offsets y, and \(Z\)
consist of the primitive elements \(2m+z\) with
\(\delta \le z<m+\delta\), recorded by z. Treat all four alphabets
R,H,Y,Z as disjoint. Write \(b=|Y|\), \(d=|Z|\). Every positive
decomposable element below \(c+m\) has a factorization into left
primitives, since a summand \(\ge c\) is impossible.

For the least representative w of each class modulo \(m\), we have
\(w<c+m\). Omit those w that are primitive and \(\ge c\). There are A
omissions, one per right primitive. Each remaining w has a factorization
by letters from the four alphabets, including the empty word for 0.
Indeed \(m\) cannot occur in any positive Apéry element. Choose the
lexicographically first multiplicity vector in any fixed order of the
letters. This set \(I\) of chosen multisets is closed under taking
submultisets. A subword of an Apéry factorization itself represents an
Apéry element, since otherwise one could subtract \(m\). A better
factorization of a subword would improve the original. A proper subword
has weight \(<c\), since a removed letter has weight \(>m\). This
diagram uses the factorization approach of
Svoray~\cite{svoray} and
Uyar~\cite{uyar}, with the right primitive letters
omitted.

Write w(u) for the sum of actual generators represented by u. Set

\[
D(u)=\left\lfloor\frac{c+m-1-w(u)}m\right\rfloor,\qquad s(u)=w(u)+D(u)m-3m.
\]

D(u) counts the elements below \(c\) in the column. Call \(D>0\) active
and \(D=0\) terminal. The translated points \(3m+s(u)\) are precisely
the decomposable elements of \([c,c+m)\), one per retained column, since
translating an active column gives a sum with \(m\). Thus the \(s\) are
distinct integers in \([\delta ,m+\delta )\), the missing positions
number A, and \(\sum D(u)=n\).

An insertion of letter i into \(u\in I\) is blocked if \(u+i\) is absent
from \(I\). Define \(B\) as the sum of \((u_i+1)D(u)\) over blocked
insertions, and put

\[
\begin{aligned}C(u)&=D(u)+\sum_{i:u_i>0}u_i\bigl(D(u-i)-D(u)\bigr),\\ e n&=B+\sum_{u\in I}C(u).\end{aligned}\tag{2}
\]

Indeed the sum of all insertion weights from u is \((e-1+|u|)D(u)\),
where \(|u|\) counts letters. Legal weights reindex as the positive
deletion terms in \(C\). Subtracting the \(|u|D(u)\) terms proves (2).
The depth drops by at least one per insertion. This is the marked
insertion identity; compare Uyar~\cite[Section 3]{uyar}
and Svoray~\cite[Section 2]{svoray}.

Here is the full charge table. Write \(X=R\cup H\), and use the offsets
of the letters to form sums \(p\). For pairs without \(Z\), \(p\) is the
sum of the two offsets. The same convention holds for triples and
quadruples.

{\def\LTcaptype{table} 
\begin{longtable}[]{@{}lrrl@{}}
\toprule\noalign{}
word & \(D\) & \(C\) & \(s\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
empty & 4 & 4 & \(m\) \\
\(X\) & 3 & 4 & \(m+a\) \\
\(Y\) & 2 & 4 & y \\
\(Z\) & 1 & 4 & z \\
\(XX\), \(p<\delta\) & 2 & 4 & \(m+p\) \\
\(XX\), \(p\ge \delta\) & 1 & 5 & \(p\) \\
\(XY\), \(p<m+\delta\) & 1 & 4 & \(p\) \\
\(XY\), \(p\ge m+\delta\) & 0 & 5 & \(p-m\) \\
\(YY\), \(p<m+\delta\) & 1 & 3 & \(p\) \\
\(YY\), \(p\ge m+\delta\) & 0 & 4 & \(p-m\) \\
\(XZ\) & 0 & 4 & \(a+z\) \\
\(YZ\) & 0 & 3 & \(y+z\) \\
active triple & 1 & 4 & \(m+p\) \\
terminal triple & 0 & \(3+j\) & \(p\) \\
quadruple & 0 & 4 & \(m+p\) \\
\end{longtable}
}

For a terminal triple, j counts the three pair occurrences with offset
sum \(<\delta\). The table follows by substituting into (2). In
particular \(XX\) is always active since \(p<2\delta \le m+\delta\). No
\(ZZ\) pair fits, and no triple can contain \(Z\). Active triples have
\(p<\delta\) and consist entirely of \(X\). A quadruple has \(p<\delta\)
and only \(X\) letters, with all four triple parents active. Five
letters are impossible.

Two ways of using (2) will be helpful.

\begin{itemize}
\tightlist
\item
  \(W_{0}=B+\sum (C-4)+\rho\). Since \(\rho\) is the number of integers
  in \([2\delta ,m+\delta )\), all charges 3 there can be covered for
  free. Every charge 3 below \(2\delta\) is a terminal \(XXX\) with
  every pair sum \(\ge \delta\), hence an \(HHH\) or \(RHH\). Indeed
  with a \(Y\) the opposite pair would have sum \(\ge \delta\), and two
  \(R\) letters already sum to \(<\delta\). This leaves every positive
  term \(C-4\) and every blocked insertion available.
\item
  Call \(s\) early if \(s<3\delta /2\) and late otherwise. Set cost 5
  early and 3 late. There are \(\lceil \delta /2 \rceil\) early
  positions. Including missing positions the costs sum to
  \(c+\varepsilon\), where \(\varepsilon\) is 0 or 1 according as
  \(\delta\) is even or odd. Consequently
\end{itemize}

\[
F=B+\sum_u(C(u)-\operatorname{cost}(u))+2\,(\text{number of late missing positions})+\varepsilon.\tag{3}
\]

In particular a terminal triple with \(C=3\) must be late, by adding its
three pair inequalities.

\section{Counting the low and high
letters}\label{counting-the-low-and-high-letters}

Let \(v\) count chosen \(HH\) pairs and let \(T=h(h+1)/2\). For
\(a\in R\) let \(K_a\) be the set of \(g\in H\) such that ag is chosen
and \(a+g\ge \delta\). Put \(k_a=|K_a|\). Let \(U\) count chosen \(HHH\)
of offset sum \(<2\delta\). Then \(3U\le (h+2)v\) by marked insertions
of an \(H\) at a chosen \(HH\). A missing \(XX\) pair has blocked weight
6, including a repeated pair which has one insertion of multiplicity 2.

Assume \(h\ge 2\). With \(u=(r+2)/3\), the following bound holds.

\[
\begin{aligned}W_0\ge{}&6(T-v)+v-U\\&+\sum_{a\in R}\max\left(v-hk_a,-\frac{k_a(k_a-1)}2\right)\\&+\sum_{\substack{a,a'\in R\\a\le a'}}\min\left(6+k_a+k_{a'},\, h-\min(k_a,k_{a'})+u\min(2,\max(k_a,k_{a'}))\right).\end{aligned}\tag{4}
\]

We justify each part, keeping the insertion sources separate.

\begin{itemize}
\tightlist
\item
  The \(HH\) pairs contribute \(6(T-v)+v\), and \(HHH\) deficits cost at
  most \(U\).
\item
  For fixed a, each chosen ag with \(g\in K_a\) contributes 1. An
  \(RHH\) deficit needs both high letters in \(K_a\), costing at most
  \(k_a(k_a+1)/2\) in total. Each chosen \(HH\) with both letters
  outside \(K_a\) contributes a further 1. Indeed insertion of a is
  blocked or the resulting triple has two short pairs, hence charge at
  least 5. Of the \(T\) possible \(HH\) pairs exactly \(h\)
  \(k_a-k_a(k_a-1)/2\) meet \(K_a\). This proves the maximum in (4), by
  also allowing the further contribution to be zero.
\item
  For a missing pair aa' of \(R\), its weight 6 is augmented by
  inserting a' at each chosen ag with \(g\in K_a\) and symmetrically for
  a'. These insertions are blocked by divisor closure. If \(a=a'\),
  their multiplicity is 2, so the same bound applies.
\item
  For a chosen aa' the depth is 2. Inserting \(g\in H\) outside
  \(K_a\cap K_a'\) contributes at least 1. A blocked insertion supplies
  2. For a chosen terminal aa'g the pair aa' is short and at least one
  other pair is short, giving \(C\ge 5\). For an active aa'g, inserting
  g again is blocked because \(2g\ge \delta\) excludes the quadruple.
  This gives the term \(h-\min(k_a,k_a')\).
\item
  At the same aa', inserting the \(r\) letters of \(R\) has \(r+2\)
  choices with multiplicity. Charge each marked choice
  \(\min(2,\max(k_a,k_a'))/3\). Blocked choices have enough weight. A
  chosen terminal \(RRR\) has \(C=6\), enough for its three marked
  deletions. For a chosen active \(RRR\), inserting any g in the union
  of the three K sets is blocked, since a quadruple cannot contain a
  pair summing to \(\ge \delta\). The size of this union bounds the
  total requested by its three marked deletions. Thus the last term of
  (4) is justified.
\end{itemize}

These counts do not reuse a surplus or a blocked insertion. For example,
a blocked insertion from \(RH\) in the missing \(RR\) case is different
from one from \(RR\) in the chosen \(RR\) case. The two uses of active
triples have different letter types.

For each pair a,a' the minimum in (4) is at least
\(\min(k_a,u)+\min(k_a',u)\). For the second branch this follows at once
if the larger \(k\) is at least 2 or both are zero. If the larger is 1
then \(h-1+u\ge 2\), since \(r\ge 1\) when the pair exists. Summing
including diagonal pairs gives

\[
\begin{aligned}W_0\ge {}&6(T-v)-\frac{(h-1)v}{3}\\&+\sum_{a\in R}\left[\max\left(v-hk_a,-\frac{k_a(k_a-1)}2\right)+(r+1)\min\left(k_a,\frac{r+2}3\right)\right].\end{aligned}\tag{5}
\]

Under (1), if \(k_a\le (r+2)/3\) the bracket is \(\ge v\). Otherwise it
is at least \((r+1)(r+2)/3-h(h-1)/2\) \(\ge\) \((h-1)T/(3r)\). Hence
every bracket pays at least \((h-1)v/(3r)\), proving \(W_{0}\ge 0\). In
particular this works for \(h=2\), \(r\ge 1\) and \(h=3\), \(r\ge 3\)
(substitution at the smallest \(r\) suffices after division of (1) by
r). For \(h=0\) or 1 there is a direct argument. There is at most one
\(HHH\), covered by the chosen \(HH\) it requires, and each \(RHH\)
costs at most the surplus of its own chosen \(RH\).

\section{Zero or one low letter}\label{zero-or-one-low-letter}

For \(r=0\) take \(h\ge 2\). For \(r=1\) take \(h\ge 3\). The smaller
cases already satisfy \(W_{0}\ge 0\). We will first argue under
\(W_{0}<0\) and use (3). The estimate \(F\ge h-1\) when \(r=0\) will
require one small adjustment, given at the end.

Let \(k\) count letters \(y\in Y\) having no active gy with \(g\in H\).
From each chosen \(HH\) pair insertion of such a y is blocked. Every
potential \(RHH\) deficit also needs a chosen \(HH\). Hence

\[
W_0\ge6(T-v)+kv+v-\frac{h+2}{3}v-rv.\tag{6}
\]

For \(r=1\), negativity forces \(k<(h+2)/3\) and
\(v>9h(h+1)/(h+20)>h+1\). For \(r=0\) it forces \(k<(h-1)/3\). We give
the \(r=1\) accounting first.

For the \(Y\) and \(Z\) terms of (3), the possible negative
contributions are as follows, each costing at most one per word.

\begin{itemize}
\tightlist
\item
  The \(Z\) letters and \(RZ\) pairs cost at most 2d, covered by the
  \(d(d+1)\) blocked insertions from \(Z\) to \(Z\). \(HZ\) and \(YZ\)
  pairs are late.
\item
  For each y the unit, the \(RY\) pair and the \(RRY\) triple cost at
  most 3 together. Indeed a terminal \(RRY\) has the \(RR\) pair short.
  No other triple with \(Y\) costs anything, since two \(H\) letters
  have sum \(\ge \delta\) and one \(Y\) and one \(H\) already sum to
  \(\ge 3\delta /2\).
\item
  Terminal \(YY\) pairs may cost one each. Active \(YY\) pairs are late.
\end{itemize}

To cover the 3 per y, choose three distinct chosen \(HH\) pairs with
three distinct marked endpoints g. They exist since \(v\ge h+2\ge 5\).
Greedily mark an endpoint, then a new one on a different pair, then a
third on a pair not supported by those two endpoints (at most three
pairs are supported there). For each marked pair, if gy is active it
contributes 1 since its offset sum is \(\ge 3\delta /2\). Otherwise
insertion of y at that \(HH\) pair is blocked by divisor closure. This
supplies 3, using distinct terms for each y.

For a terminal yy' having at least one endpoint y with some active gy,
choose such a gy and use its blocked insertion of y'. It is blocked
because a terminal pair cannot occur in a longer word. Distinct yy' give
distinct blocked insertions. For the remaining at most \(k(k+1)/2\)
terminal pairs we have \(k(v-3)\) unused blocked insertions at \(HH\) by
the \(k\) letters. This suffices since \(v\ge h+2\) and \(k<(h+2)/3\).

It remains to count the words over \(X\) only. Under (3) \(H\)
contributes \(h\). \(HH\) and \(RH\) with offset sum \(\ge \delta\) have
nonnegative balance. An \(RH\) with sum \(<\delta\) is late, since its
position is \(m+a+g\) with \(g\ge \delta /2\). \(HHH\) is late. An early
\(RHH\) has both \(RH\) sums \(<\delta\) by deleting each \(H\) in turn,
so has charge 5. A quadruple containing \(H\) is late. There is only one
low letter a. Apart from the empty word and a, each costing at most 1,
the only possible costs are aa, aaa, aaaa and aag for \(g\in H\), each
at most 1. If aa is absent there are no such words and \(h\ge 3\)
suffices.

Suppose aa is present. For \(4a\ge \delta\), the pair aa is late and
contributes 1. Inserting a there is either blocked or gives aaa, active
and late with charge 4, or terminal with charge 6. Each gives at least
one unit. The quadruple aaaa is excluded. Thus the empty word and a are
covered, and \(h\) covers all aag.

If \(4a<\delta\), at most five units are needed for the empty word and
the powers of a. For each g with \(a+g\ge \delta\) we have
\(2g>3\delta /2\), so gg supplies 2 if chosen, or 6 in blocked weight if
absent. This more than pays for aag and leaves at least 1. For g with
\(a+g<\delta\), insertion at aa is blocked, or aag is terminal with
charge 6, or aag is active and insertion of g at aag is blocked by
\(2g\ge \delta\). Each gives at least 1. Together with the \(h\) units
from \(H\) this gives \(2h\ge 6\). The blocked weights used here were
not used for \(Y\) or \(Z\). This finishes \(r=1\).

For \(r=0\) we show the sharper \(F\ge h-1\). If \(W_{0}\ge h-1\) this
is immediate, so assume \(W_{0}<h-1\) in place of negativity. Equation
(6) gives

\[
\left(6+\frac{h-1}3\right)v>6T-(h-1),\qquad k<\frac{h-1}3+\frac{h-1}v.
\]

In particular \(v\ge h+1\), since \(6(T-h)-(h-1)h/3\ge h-1\) for
\(h\ge 2\). Thus \(k<(h-1)/3+1\) and \(v-1\ge (k+1)/2\). Only the unit y
can cost one per y in the first \(Y\) calculation, so a single marked
\(HH\) suffices. The same terminal \(YY\) accounting works using
\(k(v-1)\) unused insertions. The \(Z\) terms are covered as before. All
\(H\) words except the empty word give at least \(h\) in total, and the
empty word costs at most one. This gives \(F\ge h-1\). The bound for
\(h=1\) follows from \(W_{0}\ge 0\).

\section{Two low and three high
letters}\label{two-low-and-three-high-letters}

Now \(r=2\), \(h=3\), \(T=6\). Suppose \(W_{0}<0\). In (5) the brackets
for \(k_a=0,1\) are at least \(v\), for \(k_a=2\) at least 3, and for
\(k_a=3\) at least 1. It follows first that \(v=6\) (if \(v\le 5\) the
leading terms alone are positive), then that both \(k_a\) equal 3.
Otherwise \(W_{0}\ge -4+3+1=0\).

At these values the lower bound is \(-2\). We record what can still
occur if the integer \(W_{0}\) is negative.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every \(RR\) is present, since its absence gives 12 instead of 8/3 in
  (4). There must be an \(HHH\) with sum below \(2\delta\) since
  replacing the bound \(U\le 10\) by \(U=0\) would add 10. With
  \(\beta =min\) \(H\) we have \(\delta /2<\beta <2\delta /3\). Indeed
  \(a+\beta \ge \delta\) for both low a. Thus
  \(\delta /3<\delta -\beta \le a<\delta /2\). All \(X\) triples are
  terminal and quadruples are impossible.
\item
  At most one unit of blocked weight beyond that used in (4) is
  available, since the bound there is \(-2\). In particular \(d=0\) by
  the \(d(d+1)\) blocked \(ZZ\) insertions. Every gy with \(g\in H\) and
  \(y\in Y\) is active, since otherwise inserting y at the three \(HH\)
  containing g would be blocked. Every \(YY\) pair is active as well.
  Otherwise insertion of its second letter at the three active pairs of
  its first letter with \(H\) would be blocked. These blocked insertions
  are all disjoint from the counts in (4).
\end{enumerate}

Use (3). The three \(H\) letters cover the empty word and the two \(R\)
letters. The three \(RR\) are late, giving 3 total. The four possible
\(RRR\) each give at least 1 if present (charge 6), or at least 1 in
blocked weight if absent by insertion at a chosen \(RR\). The nine
\(RRH\) cost at most 9 total. All remaining \(X\) words give nonnegative
balance. For each y the three active Hy pairs give 3, covering its unit
and its two \(RY\) pairs. Every triple with \(Y\) is late since even the
two smallest \(X\) offsets have sum \(>2\delta /3\). Active \(YY\) is
late. The resulting bound is \(-2\).

There are two extra units. Consider the single integer
\(s=\lceil 3\delta /2 \rceil\). It satisfies \(s<\delta +\beta\), since
there are two distinct integer low offsets \(a\ge \delta -\beta\)
strictly below \(\delta /2\). If missing it gives 2 in (3). Otherwise
check which word occupies it.

\begin{itemize}
\tightlist
\item
  \(H\) letters and \(HY\) have position \(\ge \delta +\beta\). So do
  \(HHH\) triples and \(RHH\) by their pair bounds, and \(YY\) since it
  is active. \(RR\) has position
  \(\ge m+2(\delta -\beta )>\delta +\beta\), using \(3\beta <2\delta\).
  \(RRR\) has position \(<3\delta /2\).
\item
  A triple with \(Y\) has position
  \(\ge \delta +2(\delta -\beta )>\delta +\beta\).
\item
  The empty word, an \(R\) or \(Y\) letter, an \(RY\) pair or an \(RRH\)
  triple gives at least 1 here instead of its budgeted \(-1\). An \(RH\)
  or \(HH\) pair has charge 5 and gives 2 instead of zero.
\end{itemize}

This exhausts the table. Thus \(F\ge 0\) also in this last case.

\section{Consequences of the profile
estimates}\label{consequences-of-the-profile-estimates}

The conditions of the theorem now follow. In particular the proof
handles all later-level profiles with \(r+h\le 5\), and all those with
arbitrarily many upper first-level elements and at most one lower one.
When \(h\ge 2\) and \(r\ge h-1\), the last inequality in (1) is
equivalent to \(2(r+1)(r+2)\ge 3h(h-1)+h(h^{2}-1)/r\). Its leading ratio
threshold is \((1+\sqrt{3})/2\) for r/h as \(h\) tends to infinity. No
empirical distribution of the offsets is used.

\section{A finite bound with only the upper count
fixed}\label{a-finite-bound-with-only-the-upper-count-fixed}

\textbf{Additional conclusion of the theorem.} Every counterexample has

\[
h\ge4,\qquad 2\le r,\qquad r+1<\frac{3h}2,\qquad m<25000h^3.\tag{7}
\]

Thus fixing just \(h\) leaves finitely many candidates, even with
arbitrarily many generators initially allowed at the later levels. The
numerical constant is chosen for simple estimates. This does not assert
practical exhaustibility at the upper limit.

Here are details, since finiteness for the Wilf inequality by itself
would not suffice. We adapt the two-end argument of Ali
Uyar~\cite[Sections 5--7]{uyar}. The switching and
product estimates below are his argument. We use the omitted-column
diagram (2) and supply bounds on its nonterminal triples, quadruples and
short terminal words in terms of \(h\) and the blocked weight.

Suppose \(F<0\). The preceding results give \(h\ge 4\) and \(r\ge 2\).
If \(r+1\ge 3h/2\) then \(r\ge h\), the left side of (1) divided by
\(r\) is at least \(9h^{2}/2\), and the right side divided by \(r\) is
\(<4h^{2}\). Thus (1) holds, contradicting \(F<0\). By the first
accounting after (2) the only possible unit deficits are the \(U\) words
and at most rv words of type \(RHH\). In particular

\[
A+B<\left(r+\frac{h+2}3\right)v<2hv\le h^2(h+1)\le\frac54 h^3.\tag{8}
\]

Here \(v>0\), since otherwise no deficit is possible. Assume for
contradiction \(m\ge 25000h^{3}\), so \(m\ge 1600000\) and
\(A+B<m/20000\).

Let \(t_{0},t_{1}\) count active triples \(RRR\), \(RRH\). These are the
only active triple types since their offset sums must be below
\(\delta\). Write \(t=t_{0}+t_{1}\). Let \(Q\) count quadruples and
\(Q_{1}\) count those with one \(H\). All insertions of \(H\) into
\(RRH\) are blocked. Of the \(h\) \(t_{0}\) insertions of \(H\) into
\(RRR\), the legal ones give exactly \(Q_{1}\). Also
\(3Q_{1}\le (r+2)t_{1}\) by reinserting an \(R\) into \(RRH\) with
multiplicity. Consequently

\[
\begin{aligned}h t_1&\le B,\qquad h t\le B+Q_1\le B+\frac{(r+2)B}{3h}\le 2B,\\4Q&\le(r+h+3)t\le3ht\le6B.\end{aligned}\tag{9}
\]

These two bounds use that each legal quadruple has only \(X\) letters.

Write \(p\) for the number of active pairs, \(q\) for the number of
terminal pairs, and T' for the number of terminal triples. Since the
alphabet has \(e-1\) letters, counting the marked insertions at active
pairs gives

\[
(e+1)p\le3(T^\prime+t)+B\le3m+B.\tag{10}
\]

A letter belonging to no active pair cannot be inserted legally at any
of the \(v\) chosen \(HH\). Thus there are fewer than 2h such letters by
(8). Any terminal pair with a letter i belonging to an active pair ij
gives a blocked insertion of its other letter at ij. A specified blocked
insertion can arise from at most two terminal pairs, according to the
choice of i from ij. Hence

\[
q\le2B+\frac{(2h)(2h+1)}2\le2B+\frac54h^3.
\]

There are at most \(\binom{e+2}{3}\) formal words of length at most
three. If \(e<200\), then
\(m\le \binom{201}{3}+Q+A\le 1333300+5m/40000\), contradicting
\(m\ge 1600000\). Also \((e-1)e\le 2(p+q)+B\le 2m+B\), by counting
marked insertions from letters, with every missing pair costing at least
two. We have

\[
\begin{gathered}e\ge200,\qquad e+1<0.002m,\qquad p<0.015m,\\q+Q+t+A<0.001m,\qquad 3t+B\le\frac52 B.\end{gathered}\tag{11}
\]

Indeed \(e+1\le 2+\sqrt{2m+B}\), and the remaining bounds follow from
(8)--(10), \(h\ge 4\) and \((3+1/20000)/201<0.015\). Decimals here are
exact rationals.

\subsection{Switching between letters}\label{switching-between-letters}

For a letter with actual generator g use one of the two values

\[
f(g)=6g-2c,\qquad f(g)=2(c+m)-6g
\]

with the same choice for all letters. The two values add to 2m. Thus the
two sets defined by \(f(g)<m\) are disjoint. Choose the orientation in
which that set (called small) has size a no larger than the size b' of
its complement. Then \(b'\ge 100\). Let \(T_j\) count all chosen triples
with j small occurrences and \(P_j\) count active pairs with j small
occurrences. For \(j=0,1,2\) marked deletions give

\[
\begin{aligned}(j+1)T_{j+1}&\le(a+j)P_j,\\(b^\prime+2-j)P_j&\le(3-j)T_j+B.\end{aligned}
\]

It follows that \(3b'T_{3}\le (b'+2)(T_{2}+B)\), \(2T_{2}\le 2T_{1}+B\)
and \(T_{1}\le 3T_{0}+B\). Thus \(T_{1}\ge T_{2}-B/2\) and
\(T_{0}\ge T_{2}/3-B/2\). Since \(\sum T_j\le m\), these imply
\(7(T_{2}+B)+3T_{3}\le 3m+10B\). Combining,

\[
(24b^\prime+6)T_3\le(b^\prime+2)(3m+10B),\qquad T_3<0.128m.\tag{12}
\]

where \((b'+2)/(24b'+6)\le 1.02/24\) and \(B<m/20000\).

\subsection{The end with fewer small
letters}\label{the-end-with-fewer-small-letters}

Extend f to words by addition. On terminal triples, f equals six times
the distance of w from \(c\) or from \(c+m\). Those with \(f\ge m\) have
at most \(5m/6+1\) possible distinct integer weights. Of the others let
E count those with at least one nonsmall letter. Then

\[
T^\prime\le T_3+E+\frac{5m}6+1.
\]

Each triple in E gives, on deleting a nonsmall letter, a negative-f
active pair. It also contains a negative-f letter. Let k' count negative
letters and R' count negative active pairs. Reinsert the nonsmall
letter, or reinsert a negative letter into a pair still containing a
nonsmall letter, respectively. This gives \(E\le (e+1)R'\) and
\(E\le (k'+1)p\), since the second parent has at most one negative
occurrence. At a negative pair there are at least \(k'+1\) marked
insertions of a negative letter. Each is blocked or leads to an active
triple since terminal triples have nonnegative f.~Thus
\((k'+1)R'\le 3t+B\), whence

\[
E^2\le(3t+B)(3m+B)<(0.020m)^2.\tag{13}
\]

Finally \(m=e+p+q+t+T'+Q+A\). Combining (11)--(13) yields

\[
\begin{aligned}\frac m6&\le(e+1)+p+(q+Q+t+A)+T_3+E\\&<(0.002+0.015+0.001+0.128+0.020)m=0.166m<\frac m6.\end{aligned}
\]

This proves (7). The reduction in the exponent of \(m\) here depends on
the bounds (8)--(10) for the omitted-column diagram. No later generator
count occurs in (7).

\section{Sharp form of the
obstruction}\label{sharp-form-of-the-obstruction}

There is a simpler exact interpretation of the boundary in (1). Define

\[
\Phi(r,h)=2\binom{r+2}3-r\binom h2-\binom{h+1}3.
\]

Then at every fixed pair (r,h), even allowing all later generators,

\[
W_0\ge\min\{0,\Phi(r,h)\}.\tag{14}
\]

Moreover for each \(r,h\ge 0\) there are depth-four examples with
\(W_{0}=\Phi (r,h)\). Thus a negative \(W_{0}\) is possible \textbf{if
and only if} \(\Phi (r,h)<0\), and in that case its minimum is precisely
\(\Phi\). A counterexample to Conjecture 6.2 would also have to satisfy
\(0\le A<-\Phi\). No assertion is needed about the minimum positive
value when \(\Phi >0\).

To prove (14) take \(h\ge 2\) since \(h\le 1\) was handled above. Write

\[
G=\frac{(r+1)(r+2)}3-\frac{h(h-1)}2,\qquad\Phi=rG-\frac{(h-1)T}3.
\]

For \(k_a>(r+2)/3\) each bracket in (5) is at least \(G\). For
\(k_a\le (r+2)/3\) it is at least \((r+1)k_a-k_a(k_a-1)/2\ge 0\). Thus
if \(G\le 0\) all brackets are \(\ge G\) and (14) follows from
\(v\le T\). If \(G>0\) then \(r\ge h-1\), since otherwise
\((r+1)(r+2)\le (h-1)h\). As in §2 all brackets are now at least
\(\min(v,G)\). For \(v\ge G\) the same estimate by \(\Phi\) applies. For
\(v<G\), the contribution rv covers \((h-1)v/3\), proving nonnegativity.

Here is an explicit family certifying sharpness. This uses the familiar
distinct-multiset-sums construction for a bounded number of summands.
Let \(x=r+h\) and choose any integer \(N\ge 5^{x+1}\). Set \(m=100N\)
and take \(m\) and the x generators \(m+a_i\), with

\[
a_i=40N+5^i\quad(0\le i<r),\qquad a_i=63N+5^i\quad(r\le i<x).
\]

Adjoin every integer \(\ge 4m\). The total perturbation from any
multiset of at most three offsets is \(<N\), and base-5 expansion
distinguishes all the multisets. The coefficients in units of N for the
empty word, the two singleton types, the three pairs and the four
triples are

\[
0\mid 40,63\mid 80,103,126\mid 120,143,166,189.
\]

These are pairwise distinct modulo 100 and avoid 99. Hence all such
multisets have distinct residues modulo \(m\) and none has residue
\(m-1\). Four non-m letters already weigh \(>5m\). It follows that
\(4m-1\) is absent, so \(c=4m\), and that the specified left generators
are exactly the left primitives (all are below 2m). Every multiset of
length \(\le 3\) has weight \(<5m\). They therefore give exactly the
retained columns, since any element of the original monoid generated
below 5m, before adjoining the tail, is one of these words plus copies
of \(m\). New elements in this window supplied only by the tail are
omitted right primitive representatives. In particular

\[
\begin{aligned}|D|&=1+x+\binom{x+1}2+\binom{x+2}3,\\ n&=4+3x+\binom{x+1}2+\binom{r+1}2.\end{aligned}
\]

Indeed only \(RR\) pairs have depth two, every other pair has depth one,
and every triple is terminal. Substituting in \((x+1)n-4|D|\) gives
\(\Phi\). These examples have many right primitives and do not refute
the target inequality. The \(m=1200\), \(r=2\), \(h=3\) example in the
archived computations attains the same sharp lower bound at much smaller
multiplicity.

In particular \(W_{0}\ge -\binom{r+h+1}{3}\ge -\binom{e}{3}\) for all
depth-four semigroups, since \(\binom{r+h+1}{3}-\binom{h+1}{3}\ge r\)
\(\binom{h}{2}\). The case with all first-level offsets high recovers
the extremal values exhibited by Eliahou and Fromentin. The new point
proposed for review is the matching lower bound even when later
generators are present and its refinement by the two first-level counts.

\section{The Eliahou--Fromentin extremal questions}

The statements in this section refer to \cite[Section~4.1,
pp.~12--13]{ef}, the arXiv version dated 10 October 2017.
Their \(n=|P\cap L|\) is our \(e\).
Fromentin's habilitation \cite[printed p.~123]{habilitation}
also contains the unshifted question as Conjecture 5.25.
The journal-version wording has not been verified, and no claim is
made about it.

\subsection{The bound in Conjecture 4.2}

The charge table leads directly to the sharp unshifted bound, without
the weighted analysis of \(F\).
Put \(x=r+h\) and let \(p\) count the chosen \(XX\) pairs with
offset sum at least \(\delta\), each contributing one to \(W_0\).
After using the \(\rho\) positions for the charges 3 at \(s\ge2\delta\),
the only remaining deficits are chosen \(XXX\) triples of total offset
less than \(2\delta\), with all their three pair sums at least
\(\delta\). Write \(u\) for their number. Each of the \(u\) triples
has three marked deletions, including multiplicity, to the \(p\) pairs.
Each such pair has at most \(x+2\) marked insertions of an \(X\) letter.
Therefore
\[
 3u\le (x+2)p,\qquad
 W_0\ge p-u\ge-\frac{(x-1)p}{3}.
\]
When \(x=0\) there are no deficits. Otherwise
\(p\le\binom{x+1}{2}\), so
\[
 W_0\ge-\binom{x+1}{3}\ge-\binom e3.
\]
This proves the stated Conjecture 4.2. Sharpness follows from the
family in Section~7 with \(r=0,h=e-1\).
The upper-only construction is related to the known families in
\cite[Corollary~3.4]{ef}; a qualification of Proposition~3.3 itself
is supplied below.

For \(e\ge3\), equality forces \(x=e-1\), all
\(\binom{x+1}2\) possible \(XX\) pairs chosen and long, and
\(3u=(x+2)p\), saturating all triple insertions.
The diagonal pairs show that all offsets lie in \(H\).
Thus every non-\(m\) left primitive is first-level,
all formal pairs are chosen of depth one, and all formal triples
are chosen terminal words. No quadruple fits.
In this diagram
\(W_0=p-u+\rho\), so equality requires \(\rho=0\).
Conversely these conditions give equality.

In the notation \(X_i,S_i\) of \cite{ef}, the equality case
for \(e\ge3\) is equivalently their three conditions from
Conjecture~4.3 together with \(\rho=0\):
\(P\cap L\subseteq S_1\), \(X_1\) induces a \(B_3\) set modulo \(m\),
\(X_2=\varnothing,\ X_3=2X_1\) and \(X_4\cap D=3X_1\).
Here \(X_1\) comprises the actual non-\(m\) first-level primitives.
The distinct chosen words have distinct residues, so the diagram
gives the \(B_3\) property and the displayed levels. Conversely,
that property distinguishes all triples, as well as all pairs
(by adjoining a common letter), and the prescribed Ap\'ery levels
separate words of different ranks.
The stated level conditions and \(\rho=0\) therefore give exactly
the diagram above.

\subsection{The shifted minimum in Conjecture 4.3}

The version~1 conjecture describes the minimizers of
\(W_0-\rho\) by the same three conditions, stated without
\(\rho=0\) or any assumption \(W_0<0\).
In fact, for fixed \(e\ge1\) and multiplicity free to vary, the minimum
is
\[
 \min(W_0-\rho)=-\binom e2-\binom{e+1}3 .
\]
Indeed \(W_0-\rho=B+\sum(C-4)\) by (2).
In the charge table only pairs and triples can contribute
negatively, and each deficit is at most one.
There are at most \(\binom e2\) pairs and \(\binom{e+1}3\) triples
over the \(e-1\) non-\(m\) letters. Equality requires every formal
pair and triple to be chosen, with charge three.
Considering diagonal pairs forces all non-\(m\) letters into \(Y\):
an \(X\) square has charge at least four and a \(Z\) square
cannot fit. Conversely, if all non-\(m\) letters are \(Y\)
and every formal pair and triple is chosen, the triples require the
pairs to be active. All pairs and triples have charge three, no
quadruple fits, and all insertions from active words are legal
(hence \(B=0\)). This includes the empty alphabet.

To realize the minimum, choose \(m=5^{e+1}\), \(c=3m+2\),
and adjoin the entire tail from \(c\) to the monoid generated by
\(m\) and \(m+2\cdot5^i\) for \(0\le i<e-1\).
The offset sums of length at most three are even, less than \(m\),
and encode the multisets uniquely in base five. Thus \(c-1\),
whose residue is one, is absent, and \(c\) is the conductor.
Four non-\(m\) letters have weight at least \(4m+8>c+m\).
All the displayed non-\(m\) letters are \(Y\), and the required
words are Ap\'ery representatives with terminal triples.
New right primitives from the tail are omitted. This realizes the
stated minimum.

There is also a counterexample to the characterization when the
multiplicity itself is held fixed.
Write \(\langle g_1,\ldots,g_s\rangle_c\) for the monoid generated
by the listed integers with every integer from \(c\) on adjoined.
At \(m=14,e=3\), the semigroup
\(\langle14,22,23\rangle_{56}\) satisfies all three proposed
conditions: the pairs are 44,45,46 and the triples are 66,67,68,69,
all Ap\'ery elements, the triples distinct modulo 14.
Yet its value is \(W_0-\rho=-1\).
Instead take \(\langle14,16,19\rangle_{44}\), whose Ap\'ery array
in residue order is
\[
 0,57,16,45,32,19,48,35,50,51,38,53,54,55.
\]
Its left set and the decomposable right elements are
\[
 \begin{aligned}
 L&=\{0,14,16,19,28,30,32,33,35,38,42\},\\
 D&=\{44,46,47,48,49,51,52,54,56,57\}.
 \end{aligned}
\]
Thus \(\rho=12\), \(W_0-\rho=3\cdot11-4\cdot10=-7\),
the global minimum at \(e=3\).
Both non-\(m\) primitives are level-two; indeed \(c-2m=16\)
and neither offset lies below \(\delta=2\). The first printed
condition fails.

The independent mathematical audit supplied an additional comparison
that fixes the conductor, as well as \(m\) and \(e\).
All four rows of the table have \(e=3\) and ten right decomposables.
The last two have common \(m=22,c=72\).
\begin{center}
\small
\begin{tabular}{lrrlrrr}
\toprule
Semigroup & \(\rho\)&\(n\)& conditions & \(W_0-\rho\)&\(W_0\)&\(F\)\\
\midrule
\(\langle14,22,23\rangle_{56}\)&0&13&all&\(-1\)&\(-1\)&3\\
\(\langle14,16,19\rangle_{44}\)&12&11&fail&\(-7\)&5&9\\
\(\langle22,25,26\rangle_{72}\)&16&13&all&\(-1\)&15&27\\
\(\langle22,28,29\rangle_{72}\)&16&11&fail&\(-7\)&9&21\\
\bottomrule
\end{tabular}
\end{center}
For the third row \(X_1=\{25,26\}\), \(X_2=\varnothing\),
\(X_3=\{50,51,52\}\), and the four decomposable terminal
representatives are 75 through 78, distinct modulo 22.
In the fourth row both non-\(m\) primitives are in level two.
The independent review reconstructed the Ap\'ery arrays and checked
that 71 is missing for both rows.
Thus in the same-\((m,c,e)\) optimization, the third row satisfies the
proposed conditions yet does not minimize, and the fourth row attains
the global minimum while failing the conditions. Necessity and
sufficiency of the printed characterization both fail.
None of these examples contradicts \(F\ge0\).

\subsection{Qualification of Proposition 3.3 in the cited v1}

The independent audit also observed a cross-rank collision in
\cite[Proposition~3.3, Claim~3, p.~9]{ef}.
Under the hypotheses of that proposition \(e\ge3\), \(c=4m\), and
the non-\(m\) left generators form a set \(G\) of size \(e-1\)
satisfying
\[
 \frac{3m+1}{2}\le\min G<\max G\le\frac{5m-1}{3},
 \qquad G\ \text{induces a \(B_3\) set modulo \(m\)}.
\]
The \(B_3\) condition distinguishes three-term multiset sums of the
same length, but does not by itself distinguish a singleton from
a triple. For example \(m=13\), \(G=\{20,21\}\) meets these
hypotheses, and its four triple residues are \(8,9,10,11\).
Nevertheless \(60=21+3m\). For
\(\langle13,20,21\rangle_{52}\) the exact right decomposable set is
\(\{52,53,54,55,59,60,61,62,63\}\),
\(n=13,e=3\), so \(W_0=39-36=3\) rather than \(-1\).

More precisely, write \(J=|3G\cap(G+3m)|\).
Under the proposition's hypotheses the four right decomposable
blocks are \(\{4m\}\), \(2G+m\), \(G+3m\), and \(3G\).
The first two lie below \(4.5m\) and are disjoint; the last two lie
above it. Inside each block the \(B_3\) property (and appending a
common letter for the pairs) gives the required distinctness.
The only possible collision is between the last two blocks.
The interval assumptions and distinctness of the left elements
leave the stated left count unchanged.
Thus the exact correction is
\[
 |D|=\binom{e+2}{3}-J,\qquad W_0=-\binom e3+4J .
\]
Section~7 proves sharpness with no cross-rank collision, independently
of this proposition. The extra separation in the construction of
\cite[Corollary~3.4]{ef} also gives \(J=0\). The explicit Ap\'ery
level conditions in Conjecture~4.3 likewise enforce separation,
so this qualification does not affect the equality-case argument
for Conjecture~4.2 above.
This criticism and numbering refer strictly to the v1 preprint,
not to the final journal version.

\section{Finite computations and formal scope}

Two original exhaustive methods at multiplicities \(m=2,\ldots,16\)
enumerated depth-four semigroups by Kunz-coordinate inequalities or
by increasing left primitive lists and closure below \(c+m\).
The independent reviewer instead used a successive-removal tree at
fixed \(m\), deleting a primitive larger than the current largest gap
and below \(4m\), then retaining precisely the depth-four nodes.
Filling the largest gap gives the unique parent, and the only potential
new primitive under deletion of \(z\) is \(z+m\). The independent
implementation used bit masks and also a run with undefined-behavior
checking. Neither original method supplied the independent solver's
results; the resulting tables agree.

\begin{center}
\begin{tabular}{lr}
\toprule
Statistic & Count\\ \midrule
Depth-four semigroups in the tested range & 77,441,735\\
With at least one later left primitive & 77,437,411\\
With \(r=0\) & 70,798,467\\
With both properties & 70,797,224\\
Negative \(W_0\) & 2\\
Negative \(F\) & 0\\
Zero \(F\) & 2\\
Equality in the unshifted \(e\)-bound (including \(e<3\)) & 113\\
Equality in the shifted \(e\)-bound & 212\\
\bottomrule
\end{tabular}
\end{center}
The two negative \(W_0\) cases in this finite range are
\(\langle14,22,23\rangle_{56}\) and
\(\langle16,25,26\rangle_{64}\), both with \(W_0=-1\), having
\(F=3,5\) respectively. The limited census covers conductors
at most 64; Bacher's prior negative-\(W_0\) census extends through
conductor 200. These computations are not a new classification and
cannot establish the unrestricted conjecture or exhaust the cubic
bound.

Separate diagram checks in the independent review validated the
charge identities and inequalities, including opposite tie resolutions
for Ap\'ery words, on every depth-four semigroup through \(m=9\),
eleven valid controls and 3,000 additional accepted seeded input lists:
46,154 diagram evaluations in all, not necessarily distinct inputs.
The archived source replay checked the original enumeration tables,
control arrays, finite lemmas and constructions; these computations
were completed previously and were not rerun during the manuscript
assembly.

The twelve Lean 4.36.0 supporting lemmas in the frozen evidence
are local arithmetic reductions and the finite \(m=14,c=44\)
Ap\'ery membership and counts. Their reported dependencies use
only subsets of \emph{propext}, \emph{Classical.choice} and
\emph{Quot.sound}. They do not provide an end-to-end formal proof
of the diagram, the enumeration coverage or the general mathematical
arguments.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT developed the profile bounds, extremal constructions, exact computations and supporting Lean lemmas. Separate AI-assisted reviewers checked the mathematical arguments and computational evidence. AI tools assisted with manuscript preparation. The source package for this manuscript does not include the computation or Lean files.

\section*{Lean companion}
A scoped Lean 4 companion contains 9 named theorem statements. The binomial profile inequality under explicit count hypotheses is covered; the semigroup counting proof, sharpness, and full extremal results are not formalized. The exact public \href{https://github.com/ZackaryLoevseth/q62-eliahou-profile-lean/tree/c401ec1286f0f31502348af7f6e8994b396cd075}{Lean source} and \href{https://github.com/ZackaryLoevseth/q62-eliahou-profile-lean/actions/runs/52151873341}{independent mechanical preflight run} are available. This companion verifies only its stated Lean components, not the entire manuscript.

\end{document}